\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A direct proof that Voiculescu's entropy of a homeomorphism is its topological entropy},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\cU}{\mathcal U}
\newcommand{\htop}{h_{\mathrm{top}}}
\newcommand{\htV}{\operatorname{ht}}

\title{A direct proof that Voiculescu's entropy\\ of a homeomorphism is its topological entropy}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Voiculescu defined an entropy for automorphisms of nuclear \(C^*\)-algebras by means of approximate factorizations through matrix algebras, and he proved that for the automorphism of \(C(X)\) given by a homeomorphism of a compact metric space \(X\) it is the topological entropy. His proof of the lower bound uses the variational principle and the entropy of invariant states. Neshveyev and St\o rmer gave a direct proof for zero-dimensional \(X\), and Kerr and Skalski pointed out that in general a direct proof was missing. We give one, which takes one page. A unital positive map of \(C(X)\) into a matrix algebra of rank \(r\) is a measurement whose results are points of \(X\), and a unital positive map back into \(C(X)\) gives a state for every point. If the composition is near to the identity on some functions and their translates by \(n\) maps, then the measurement in the state of a point \(x\) finds with high probability a point that is near to \(x\) under most of the \(n\) maps. No measurement can distinguish more than \(r\) states of a system of rank \(r\). So a separated set has at most \(\mathrm e^{\eta n}r\) points, with small \(\eta\).

The inequality holds for every finite family of continuous maps. Therefore the theorem is also true for the entropy along an arbitrary sequence of iterates, for which the variational principle fails in general by a theorem of Goodman, and for actions of amenable groups. We also show that the entropy of a unital endomorphism of a unital \(C^*\)-algebra is at least the topological entropy of the map that it induces on a closed invariant set of characters. There the measurements for different times need not be compatible, and we use the bound of Ambainis, Nayak, Ta-Shma and Vazirani for quantum random access codes. We prove it in a few lines with the inequality of Golden and Thompson.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The results}

Let \(X\) be a compact Hausdorff space. For an open covering \(\cU\) of \(X\) let \(N(\cU)\) be the smallest number of sets in \(\cU\) that cover \(X\). If \(\tau_1,\dots,\tau_n\) are continuous maps of a compact Hausdorff space \(Y\) into \(X\), then \(\bigvee_{k}\tau_k^{-1}\cU\) is the covering of \(Y\) by the sets \(\bigcap_k\tau_k^{-1}(U_k)\) with \(U_1,\dots,U_n\in\cU\). The topological entropy of a continuous map \(\sigma\colon X\to X\) is \cite{AKM65}
\[
\htop(\sigma)=\sup_\cU\,\lim_{n\to\infty}\frac1n\log N\Bigl(\bigvee_{k=0}^{n-1}\sigma^{-k}\cU\Bigr).
\]

Let \(A\) be a unital \(C^*\)-algebra on a Hilbert space \(H\). The \emph{rank} of a finite-dimensional \(C^*\)-algebra is the dimension of its maximal abelian subalgebras; so \(M_d(\CC)\) has rank \(d\). For a finite set \(\omega\subseteq A\) and \(\delta>0\) let \(r(\omega,\delta)\) be the smallest rank of a finite-dimensional \(C^*\)-algebra \(B\) for which there are unital completely positive maps \(S\colon A\to B\) and \(T\colon B\to B(H)\) with \(\|TS(a)-a\|<\delta\) for all \(a\in\omega\). If there are no such maps, then \(r(\omega,\delta)=\infty\). By Arveson's extension theorem this number does not depend on the representation of \(A\) on \(H\), and by theorems of Wassermann and Kirchberg it is finite for all \(\omega\) and \(\delta\) if and only if \(A\) is exact. The entropy of a unital endomorphism \(\theta\) of \(A\) is
\[
\htV(\theta)=\sup_{\omega,\delta}\,\limsup_{n\to\infty}\frac1n\log r\Bigl(\bigcup_{k=0}^{n-1}\theta^k(\omega),\delta\Bigr).
\]
Voiculescu \cite{Voi95} gave this definition for automorphisms of nuclear \(C^*\)-algebras, with values of \(T\) in \(A\), and Brown \cite{Bro99} for exact ones. He uses completely positive contractions, which gives the same entropy.

\begin{maintheorem}\label{thm:A}
Let \(X\) be a compact Hausdorff space, \(\cU\) a finite open covering of \(X\) and \(\eta>0\). There are a finite set \(\omega\subseteq C(X)\) and a \(\delta>0\) with the following property. Let \(Y\) be a compact Hausdorff space, let \(\tau_1,\dots,\tau_n\colon Y\to X\) be continuous, and let \(C(Y)\) be represented faithfully on a Hilbert space \(H\). Suppose that there are positive contractive linear maps \(S\colon C(Y)\to B\) and \(T\colon B\to B(H)\), where \(B\) is a finite-dimensional \(C^*\)-algebra of rank \(r\), with
\[
\|TS(f\circ\tau_k)-f\circ\tau_k\|\le\delta\qquad(f\in\omega,\ 1\le k\le n).
\]
Then \(N\bigl(\bigvee_{k=1}^n\tau_k^{-1}\cU\bigr)\le\mathrm e^{\eta n}\,r\).
\end{maintheorem}

The number \(\delta\) and the set \(\omega\) do not depend on \(Y\), on \(n\) and on the maps \(\tau_k\). If \((g_l)\) is a partition of unity that belongs to \(\cU\), then \(\omega\) can consist of the functions \(1\), \(g_l\) and \(\sum_lg_l^2\). There is an inequality in the other direction, which is easy and due to Voiculescu (Proposition~\ref{p:upper}): for given \(\omega\) and \(\delta\) there is an open covering \(\cU\) of \(X\) with \(r(\{f\circ\tau_k\},\delta)\le N(\bigvee_k\tau_k^{-1}\cU)\), and here one can take an abelian algebra \(B\). So for the approximation of the functions \(f\circ\tau_k\) matrix algebras are not better than functions on finite sets, up to factors \(\mathrm e^{\eta n}\) and a change of \(\omega\) and \(\delta\).

\begin{maincorollary}\label{cor:B}
Let \(\sigma\) be a continuous map of a compact Hausdorff space \(X\) into itself and \(\theta(f)=f\circ\sigma\) for \(f\in C(X)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Voiculescu)} \(\htV(\theta)=\htop(\sigma)\).
\item For every sequence \(m_1,m_2,\dots\) of nonnegative integers
\[
\sup_{\omega,\delta}\,\limsup_{n\to\infty}\frac1n\log r\Bigl(\bigcup_{k=1}^n\theta^{m_k}(\omega),\delta\Bigr)=\sup_\cU\,\limsup_{n\to\infty}\frac1n\log N\Bigl(\bigvee_{k=1}^n\sigma^{-m_k}\cU\Bigr).
\]
\item Let a group \(G\) act on \(X\) by homeomorphisms, let \(\alpha_g(f)=f\circ g^{-1}\), and let \((F_n)\) be a sequence of nonempty finite subsets of \(G\). Then
\[
\sup_{\omega,\delta}\,\limsup_{n\to\infty}\frac1{|F_n|}\log r\Bigl(\bigcup_{g\in F_n}\alpha_g(\omega),\delta\Bigr)=\sup_\cU\,\limsup_{n\to\infty}\frac1{|F_n|}\log N\Bigl(\bigvee_{g\in F_n}g\,\cU\Bigr).
\]
\end{enumerate}
\end{maincorollary}

The right-hand side in (b) is Goodman's topological sequence entropy \cite{Goo74}. If \(G\) is amenable and \(|F_ng\mathbin{\triangle}F_n|/|F_n|\to0\) for all \(g\in G\), then the right-hand side in (c) is the topological entropy of the action, and the upper limits are limits \cite[Theorem~6.1]{LiW00}.

\begin{maintheorem}\label{thm:C}
Let \(\theta\) be a unital endomorphism of a unital \(C^*\)-algebra \(A\), and let \(K\ne\emptyset\) be a closed set of characters of \(A\) with \(\chi\circ\theta\in K\) for \(\chi\in K\). Let \(\sigma(\chi)=\chi\circ\theta\) for \(\chi\in K\). Then \(\htV(\theta)\ge\htop(\sigma)\).
\end{maintheorem}

If \(A\) is not exact, then \(\htV(\theta)=\infty\), and there is nothing to prove.

\subsection{What was known}

For homeomorphisms of compact metric spaces Corollary~\ref{cor:B} (a) is Voiculescu's Proposition~4.8 in \cite{Voi95}. The inequality \(\le\) is proved there with a partition of unity. For \(\ge\) he uses the entropy of Connes, Narnhofer and Thirring for invariant states, its continuity, and the classical variational principle. Kerr and Li \cite[Proposition~3.1]{KeL05} reduced the general case to the metrizable one. Kerr wrote that it had been a problem to find a proof of this inequality that does not involve measure-theoretic entropies \cite[Remark~3.8]{Ker04}; see also \cite[Section~1]{Ker03}. With an idea of Glasner and Weiss \cite{GlW95} he found a geometric reason for a part of it: positive topological entropy gives subspaces of \(C(X)\) that are isomorphic to \(\ell_1^{d}\), with \(d\) proportional to \(n\) and with a constant that does not depend on \(n\), and matrix algebras that contain such subspaces have a rank that grows exponentially with \(d\). Skalski \cite{Ska11} repeated that there was no direct proof. The recent literature refers to Voiculescu's proposition for the inequality, for example \cite[Section~4]{JaN25}.

For zero-dimensional \(X\) there is a direct proof by Neshveyev and St\o rmer \cite[Remark~2.3]{NeS00}, for the pressure and so for the entropy, too. They apply the entropy of Connes, Narnhofer and Thirring for finitely many completely positive maps to a state that need not be invariant; for the topological entropy it is the uniform distribution on a set of points that lie in different sets of the partition \(\bigvee_{k<n}\sigma^{-k}\mathcal P\), where \(\mathcal P\) is a partition of \(X\) into open and closed sets. For general \(X\) they use the variational principle, and Kerr and Pinzari \cite[Proposition~3.6]{KeP02} refer to them for continuous maps. An earlier proof of ours, for one homeomorphism and general \(X\), is \cite[Theorem~6.3.6]{HF26}. It uses the same idea as \cite{NeS00}, with partitions of unity in the place of partitions. We have not found another direct proof for general \(X\) in the literature.

For sequences of iterates there is no variational principle in general: Goodman \cite{Goo74} showed that the topological sequence entropy can be larger than the supremum of the sequence entropies of the invariant measures. For metrizable \(X\) this is possible only if \(\htop(\sigma)=0\) \cite[Theorem~1.6]{Car25}. So the method with invariant measures does not give Corollary~\ref{cor:B} (b). Kerr and Li \cite[Section~5]{KeL05} remarked that the geometric method works for sequences too; it shows when the two sides of (b) are positive.

Theorem~\ref{thm:C} is about quotients: the characters in \(K\) define a surjective homomorphism of \(A\) onto \(C(K)\). Brown \cite[p.~49]{Bro99k} asked whether the entropy can only decrease if one passes to a quotient by an invariant ideal. If the quotient is abelian, \(A\) is exact and \(\theta\) is an automorphism, then one can deduce this also from known theorems, because every invariant measure on \(K\) defines an invariant state on \(A\) with the same entropy, and because \(\htV(\theta)\) is at least the entropy of every invariant state \cite{Voi95,Dyk01}. Germain \cite[Proposition~3.6]{Ger07} argues in this way for the abelian fibres of \(C(Z)\)-algebras with a compact space \(Z\). Kerr \cite[Corollary~3.5]{Ker04} proved without invariant measures that \(\htV(\theta)>0\) if \(A\) is separable and exact, \(\theta\) is an automorphism and \(\sigma\) is a homeomorphism with \(\htop(\sigma)>0\). Our proof is direct and gives the inequality also along sequences of iterates.

\subsection{The ideas of the proofs}

Let \(S\) and \(T\) be as in Theorem~\ref{thm:A} and also unital. We regard \(B\) as a quantum system. Since \(S\) is a positive map on \(C(Y)\), it is a measurement whose results are points of \(Y\): if \(\rho\) is a state of \(B\), then \(\rho(S(f))\) is the mean value of \(f\) for a probability distribution on \(Y\). The evaluation at \(x\in Y\), extended to a state of \(B(H)\) and composed with \(T\), is a state \(\rho_x\) of \(B\). If \(TS\) is near to the identity on a function and on its square, then the measurement in the state \(\rho_x\) finds with high probability a point at which the function has nearly the same value as at \(x\). So for suitable \(\omega\) it finds a point \(y\) such that \(\tau_k(y)\) is near to \(\tau_k(x)\) for most \(k\). For given \(y\) at most \(\mathrm e^{\eta n}\) points \(x\) of a separated set have this property. But no measurement can distinguish more than \(r\) states of a system of rank \(r\), because \(\rho(b)\le\Tr(b)\) for all states \(\rho\) and all positive \(b\in B\). So the separated set has at most \(\mathrm e^{\eta n}r\) points.

In Theorem~\ref{thm:C} the map \(S\) is defined on \(A\), and the elements \(\theta^k(a)\) need not commute. So there is a measurement for every \(k\), but in general not one for all \(k\) together, and each of them may disturb the state. This is the situation of a quantum random access code. Such a code stores a word \((i_1,\dots,i_n)\) in the state of a small quantum system such that every single letter \(i_k\) can be found with high probability by a measurement, which depends on \(k\). Ambainis, Nayak, Ta-Shma and Vazirani \cite{ANTV02} and Nayak \cite{Nay99} proved that nevertheless at most a logarithmic number of qubits is gained in comparison with classical codes, and that a system of rank \(r\) can store at most \(\mathrm e^{\eta n}r\) words of length \(n\), where \(\eta\) tends to \(0\) with the probability of an error. The proof in Section~\ref{sec:codes} has the same form as the proof of Theorem~\ref{thm:A}; the inequality of Golden and Thompson takes the place of the commutativity. The letters of our words are bits. They say whether certain functions have at \(\sigma^k(\chi)\) a value above or below certain levels, and the measurements find them if these values are not too near to the levels. For one map \(\sigma\) one can choose the levels with the help of an invariant measure, as in Misiurewicz's proof of the variational principle \cite{Mis76}. We use finitely many families of levels instead, such that every number is near to a level of at most one family. Then one of these families is good on average.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its results have not yet been reviewed and understood in full by a human reader.

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proof}

Let \(\Tr\) be the trace on the finite-dimensional \(C^*\)-algebra \(B\) that has the value \(1\) at minimal projections. So \(\Tr(1)\) is the rank \(r\) of \(B\). A positive functional \(\rho\) on \(B\) is given by its density: \(\rho(b)=\Tr(D_\rho b)\) with \(D_\rho\in B_+\). If \(\rho(1)\le1\), then \(\Tr(D_\rho)\le1\), hence \(D_\rho\le1\), and
\begin{equation}\label{eq:trace}
\rho(b)\le\Tr(b)\qquad(b\in B,\ b\ge0).
\end{equation}
This is the reason why no measurement can distinguish more than \(r\) states.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
Let \(\cU=\{U_1,\dots,U_p\}\), and let \(g_1,\dots,g_p\) be a partition of unity on \(X\) with \(g_l=0\) outside \(U_l\). Let \(q=\sum_lg_l^2\), and let \(\omega\) consist of the functions \(1\), \(g_1,\dots,g_p\) and \(q\). Let \(G=(g_1,\dots,g_p)\colon X\to\RR^p\), and let \(|\cdot|\) be the Euclidean norm of \(\RR^p\). Since \(G(X)\) is compact, \(X\) is the union of finitely many sets \(X_1,\dots,X_s\) such that \(|G(u)-G(v)|<\frac1p\) for \(u,v\in X_i\). We choose first \(\beta>0\) and then \(\delta\in(0,\frac12]\) with
\[
\log\bigl(1+s\,\mathrm e^{-\beta/4p^2}\bigr)\le\frac\eta2,\qquad(2+6\beta)\,\delta\le\frac\eta2 .
\]
Let \(Y\), \(\tau_1,\dots,\tau_n\), \(S\), \(T\) and \(B\) be as in the theorem, and let \(G_k=G\circ\tau_k\).

\emph{Separated points.} Let \(E\subseteq Y\) be a maximal set such that for any two different points \(x,x'\in E\) there is a \(k\) with \(|G_k(x)-G_k(x')|\ge\frac1p\). Then \(\tau_k(x)\) and \(\tau_k(x')\) do not belong to the same set \(X_i\). So \(E\) has at most \(s^n\) elements. Let \(y\in Y\). Since \(E\) is maximal, there is an \(x\in E\) with \(|G_k(x)-G_k(y)|<\frac1p\) for all \(k\). For every \(k\) there is an \(l=l(k,x)\) with \(g_l(\tau_k(x))\ge\frac1p\), and then \(g_l(\tau_k(y))>0\) and \(\tau_k(y)\in U_l\). So \(y\) belongs to the set \(\bigcap_k\tau_k^{-1}(U_{l(k,x)})\), which depends only on \(x\). Hence
\[
N\Bigl(\bigvee_{k=1}^n\tau_k^{-1}\cU\Bigr)\le|E| .
\]

\emph{The points of \(E\) that are near to a given point.} For \(x\in E\) let \(H_x=\sum_k|G_k-G_k(x)|^2\). This is a function in \(C(Y)\). We show that for every \(y\in Y\)
\begin{equation}\label{eq:sum}
\sum_{x\in E}\mathrm e^{-\beta H_x(y)}\le\bigl(1+s\,\mathrm e^{-\beta/4p^2}\bigr)^n\le\mathrm e^{\eta n/2} .
\end{equation}
Let \(K(x)\) be the set of all \(k\) with \(|G_k(x)-G_k(y)|\ge\frac1{2p}\), and for \(k\in K(x)\) let \(i_k(x)\) be an index with \(\tau_k(x)\in X_{i_k(x)}\). If two points \(x,x'\in E\) have the same set \(K(x)=K(x')\) and the same indices, then \(|G_k(x)-G_k(x')|<\frac1p\) for all \(k\), and so \(x=x'\). Hence for every set \(K\subseteq\{1,\dots,n\}\) there are at most \(s^{|K|}\) points \(x\in E\) with \(K(x)=K\), and for these \(H_x(y)\ge|K|/4p^2\). So the sum is at most \(\sum_Ks^{|K|}\mathrm e^{-\beta|K|/4p^2}\), and this is the second expression in \eqref{eq:sum}.

\emph{The comparison with the rank.} For \(x\in E\) let \(\eps_x\) be a state of \(B(H)\) that extends the evaluation \(f\mapsto f(x)\) on \(C(Y)\), and let \(\rho_x=\eps_x\circ T\) and \(\mu_x=\rho_x\circ S\). These are positive functionals on \(B\) and on \(C(Y)\), and their values at \(1\) are at most \(1\). For \(f\in\omega\) the number \(\mu_x(f\circ\tau_k)=\eps_x(TS(f\circ\tau_k))\) differs from \(f(\tau_k(x))\) by at most \(\delta\). So \(\mu_x(1)\ge1-\delta\), and since the numbers \(g_l(\tau_k(x))\) have the sum \(1\),
\[
\mu_x(H_x)=\sum_{k=1}^n\Bigl(\mu_x(q\circ\tau_k)-2\sum_{l=1}^pg_l(\tau_k(x))\,\mu_x(g_l\circ\tau_k)+q(\tau_k(x))\,\mu_x(1)\Bigr)\le3\delta n .
\]
By Jensen's inequality for the state \(\mu_x(1)^{-1}\mu_x\) of \(C(Y)\)
\[
\mu_x(\mathrm e^{-\beta H_x})\ge(1-\delta)\,\mathrm e^{-3\beta\delta n/(1-\delta)}\ge\mathrm e^{-(2+6\beta)\delta n}\ge\mathrm e^{-\eta n/2} .
\]
Now we use that \(S\) is positive, \eqref{eq:trace} and \eqref{eq:sum}:
\[
\mathrm e^{-\eta n/2}\,|E|\le\sum_{x\in E}\rho_x\bigl(S(\mathrm e^{-\beta H_x})\bigr)\le\Tr S\Bigl(\sum_{x\in E}\mathrm e^{-\beta H_x}\Bigr)\le\mathrm e^{\eta n/2}\,\Tr S(1)\le\mathrm e^{\eta n/2}\,r .
\]
So \(N(\bigvee_k\tau_k^{-1}\cU)\le|E|\le\mathrm e^{\eta n}\,r\).
\end{proof}

\section{The consequences}\label{sec:consequences}

\subsection{Continuous maps}

\begin{proposition}[Voiculescu]\label{p:upper}
Let \(\omega\subseteq C(X)\) be finite and \(\delta>0\). There is a finite open covering \(\cU\) of \(X\) such that for all compact Hausdorff spaces \(Y\) and all continuous maps \(\tau_1,\dots,\tau_n\colon Y\to X\)
\[
r\bigl(\{f\circ\tau_k:f\in\omega,\ 1\le k\le n\},\delta\bigr)\le N\Bigl(\bigvee_{k=1}^n\tau_k^{-1}\cU\Bigr).
\]
\end{proposition}

\begin{proof}
We choose \(\cU\) such that every function in \(\omega\) varies by at most \(\frac\delta2\) on each set of \(\cU\). Let \(V_1,\dots,V_N\) be sets of the covering \(\bigvee_k\tau_k^{-1}\cU\) that cover \(Y\), with the smallest possible \(N\). Then every \(V_l\) contains a point \(y_l\). Let \((v_l)\) be a partition of unity on \(Y\) with \(v_l=0\) outside \(V_l\). The maps \(S(f)=(f(y_1),\dots,f(y_N))\) of \(C(Y)\) into \(\CC^N\) and \(T(c)=\sum_lc_lv_l\) of \(\CC^N\) into \(C(Y)\) are unital and completely positive, and \(\|TS(f\circ\tau_k)-f\circ\tau_k\|\le\frac\delta2\).
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:B}}]
We apply Theorem~\ref{thm:A} and the proposition with \(Y=X\) to the maps \(\sigma^{0},\dots,\sigma^{n-1}\), to \(\sigma^{m_1},\dots,\sigma^{m_n}\), and to the homeomorphisms \(x\mapsto g^{-1}x\) with \(g\in F_n\). Unital completely positive maps are positive contractions, and it is enough to consider finite coverings \(\cU\). So for every \(\cU\) and \(\eta\) the right-hand sides, without the supremum, are at most \(\eta\) plus the left-hand sides for some \(\omega\) and \(\delta\), and by the proposition the left-hand sides for given \(\omega\) and \(\delta\) are at most the right-hand sides for some \(\cU\).
\end{proof}

\subsection{Other classes of maps}

Pop and Smith \cite{PoS04} and Kerr and Li \cite{KeL05} defined entropies with completely contractive maps between \(C^*\)-algebras or operator spaces, and with contractive maps through the spaces \(\ell_\infty^r\). For one homeomorphism all of them give the topological entropy \cite[Theorem~3.7]{PoS04}, \cite[Proposition~3.1]{KeL05}. By the following remark they also agree along sequences of iterates and for group actions, as in Corollary~\ref{cor:B}.

\begin{remark}\label{r:contractive}
Let \(B=M_r(\CC)\), and suppose that in Theorem~\ref{thm:A} \(S\) is completely contractive and \(T\) is contractive, but that they are not necessarily positive. Then \(N(\bigvee_k\tau_k^{-1}\cU)\le2\,\mathrm e^{\eta n}r\), for the same \(\omega\) and a smaller \(\delta\). By a theorem of Paulsen \cite[Theorem~8.3]{Pau02} there are unital completely positive maps \(\Phi_1,\Phi_2\colon C(Y)\to M_r(\CC)\) such that for \(f\ge0\) in \(C(Y)\) the matrix
\[
\begin{pmatrix}\Phi_1(f)&S(f)\\ S(f)^*&\Phi_2(f)\end{pmatrix}
\]
is positive. Let \(\eps_x(T(b))=\Tr(h_xb)\), where the trace norm of \(h_x\) is at most \(1\). The inequality of Cauchy and Schwarz gives for \(f\ge0\)
\[
|\eps_x(TS(f))|\le\Tr(|h_x|\Phi_1(f))^{1/2}\,\Tr(|h_x^*|\Phi_2(f))^{1/2}\le\tfrac12\Tr(|h_x|\Phi_1(f))+\tfrac12\Tr(|h_x^*|\Phi_2(f)).
\]
We replace \(B\) by \(M_r(\CC)\oplus M_r(\CC)\), \(S\) by \(\Phi=\Phi_1\oplus\Phi_2\), \(\rho_x\) by the positive functional \((b_1,b_2)\mapsto\frac12\Tr(|h_x|b_1)+\frac12\Tr(|h_x^*|b_2)\), and \(\mu_x\) by its composition with \(\Phi\). Then \(\mu_x(1)\le1\), and \(\mu_x(f)\ge|\eps_x(TS(f))|\) for \(f\ge0\). In particular \(\mu_x(1)\ge1-\delta\). The function \(f=2-|G_k-G_k(x)|^2\) is not negative and has the value \(2\) at \(x\). So \(\mu_x(f)\ge2-5\delta\), and \(\mu_x(H_x)\le5\delta n\). The rest of the proof does not change. The same holds for every algebra \(B\subseteq M_r(\CC)\) of rank \(r\), since one can compose \(T\) with the conditional expectation of \(M_r(\CC)\) onto \(B\). For \(B=\ell_\infty^r\) every contractive map \(S\) of \(C(Y)\) into \(B\) is completely contractive.
\end{remark}

\section{Characters}\label{sec:characters}

\subsection{Random access codes}\label{sec:codes}

Logarithms are natural, and \(h(q)=-q\log q-(1-q)\log(1-q)\) for \(0\le q\le1\). A word \(w\in\{0,1\}^L\) is stored in a state \(\rho\) of a finite-dimensional \(C^*\)-algebra \(B\), and for every \(k\) there is a measurement with the results \(0\) and \(1\) that finds the letter \(w_k\) up to a small probability of an error: an element \(a_k\in B\) with \(0\le a_k\le1\), where \(\rho(a_k)\) is the probability of the result \(1\).

\begin{proposition}[Ambainis, Nayak, Ta-Shma, Vazirani]\label{p:codes}
Let \(B\) be a finite-dimensional \(C^*\)-algebra of rank \(r\), and let \(E\ne\emptyset\) be a finite set. For \(x\in E\) let \(\rho_x\) be a state of \(B\), and for \(1\le k\le L\) let \(a_k\in B\) with \(0\le a_k\le1\). Let \(w_1,\dots,w_L\) be maps of \(E\) into \(\{0,1\}\) such that the words \(w(x)=(w_1(x),\dots,w_L(x))\) are different for different \(x\in E\), and let
\[
\kappa=\frac1{L|E|}\sum_{k=1}^L\sum_{x\in E}\bigl|\rho_x(a_k)-w_k(x)\bigr| .
\]
Then \(\log|E|\le\log r+L\,h(\kappa)\).
\end{proposition}

In \cite[Theorem~5.1]{ANTV02} and \cite[Theorem~2.3]{Nay99} all words of a given length occur, and every bit is found with at least a given probability. The proofs there use Holevo's theorem \cite{Hol73} on the information that a measurement gives. We use the inequality of Golden \cite{Gol65} and Thompson \cite{Tho65}: \(\Tr\mathrm e^{y+z}\le\Tr(\mathrm e^y\mathrm e^z)\) for self-adjoint \(y,z\in B\). An argument with exponentials of matrices, with a weaker dependence on the errors, is also in \cite[Appendix~F]{ACHKN19}.

\begin{proof}
For \(1\le k\le L\) let \(a_{k,0}=a_k\) and \(a_{k,1}=1-a_k\), and for \(w\in\{0,1\}^L\) let \(H_w=\sum_ka_{k,w_k}\). Since \(\rho_x(a_{k,w_k(x)})=|\rho_x(a_k)-w_k(x)|\), the mean value of the numbers \(\rho_x(H_{w(x)})\) over \(x\in E\) is \(\kappa L\). Let \(\beta\in\RR\). We use Jensen's inequality for the mean value over \(E\) and for the states \(\rho_x\), then \eqref{eq:trace}, and then that different \(x\) have different words:
\begin{equation}\label{eq:words}
|E|\,\mathrm e^{-\beta\kappa L}\le\sum_{x\in E}\mathrm e^{-\beta\rho_x(H_{w(x)})}\le\sum_{x\in E}\rho_x\bigl(\mathrm e^{-\beta H_{w(x)}}\bigr)\le\sum_{w\in\{0,1\}^L}\Tr\mathrm e^{-\beta H_w} .
\end{equation}
Let \(y\in B\) be self-adjoint. By the inequality of Golden and Thompson
\[
\Tr\mathrm e^{y-\beta a_{k,0}}+\Tr\mathrm e^{y-\beta a_{k,1}}\le\Tr\bigl(\mathrm e^y(\mathrm e^{-\beta a_k}+\mathrm e^{-\beta(1-a_k)})\bigr)\le(1+\mathrm e^{-\beta})\Tr\mathrm e^y ,
\]
because the convex function \(u\mapsto\mathrm e^{-\beta u}+\mathrm e^{-\beta(1-u)}\) has its largest value on \([0,1]\) at the end points. We apply this with \(k=L\) and \(y=-\beta\sum_{j<L}a_{j,w_j}\), then with \(k=L-1\), and so on. So the right-hand side of \eqref{eq:words} is at most \((1+\mathrm e^{-\beta})^L\Tr(1)=(1+\mathrm e^{-\beta})^Lr\), and
\[
\log|E|\le\log r+L\bigl(\beta\kappa+\log(1+\mathrm e^{-\beta})\bigr).
\]
For \(0<\kappa<1\) and \(\beta=\log\frac{1-\kappa}\kappa\) this is the assertion. For \(\kappa=0\) and \(\kappa=1\) we let \(\beta\) tend to \(\infty\) and to \(-\infty\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}}

Let \(\pi(a)(\chi)=\chi(a)\) for \(a\in A\) and \(\chi\in K\). This is a homomorphism of \(A\) into \(C(K)\), and by the theorem of Stone and Weierstrass it is surjective. Let \(\cU=\{U_1,\dots,U_p\}\) be an open covering of \(K\), let \(\eta>0\), and let \(g_1,\dots,g_p\) be a partition of unity on \(K\) with \(g_l=0\) outside \(U_l\). There are elements \(b_l\in A\) with \(0\le b_l\le1\) and \(\pi(b_l)=g_l\).

\emph{The levels.} We choose an integer \(t\ge1\) and a \(\delta>0\) with
\[
\kappa=\frac1{pt}+\delta\le\frac12,\qquad p^2h(\kappa)\le\eta .
\]
The numbers \(c^m_j=\frac1p\bigl(j-\frac mt\bigr)\) with \(0\le m<t\) and \(1\le j\le p\) are the numbers \(\frac i{pt}\) with \(1\le i\le pt\), each of them once. Let \(\psi^m_j\) be a continuous function of \([0,1]\) into itself with the value \(0\) at all \(u\le c^m_j-\frac1{2pt}\) and the value \(1\) at all \(u\ge c^m_j+\frac1{2pt}\). Let \(\omega\) be the set of all elements \(\psi^m_j(b_l)\) of the functional calculus. Then
\begin{equation}\label{eq:char}
\chi\bigl(\theta^k(\psi^m_j(b_l))\bigr)=\psi^m_j\bigl(g_l(\sigma^k(\chi))\bigr)\qquad(\chi\in K,\ k\ge0).
\end{equation}

\emph{Separated points.} Let \(n\ge1\), and let \(E\subseteq K\) be a maximal set such that for any two different \(\chi,\chi'\in E\) there are \(k<n\) and \(l\) with \(|g_l(\sigma^k(\chi))-g_l(\sigma^k(\chi'))|\ge\frac1p\). As in the proof of Theorem~\ref{thm:A} we see that \(N(\bigvee_{k<n}\sigma^{-k}\cU)\le|E|\). Let \(w^m_{k,l,j}(\chi)=1\) if \(g_l(\sigma^k(\chi))\ge c^m_j\), and \(w^m_{k,l,j}(\chi)=0\) otherwise. The levels \(c^m_1<\dots<c^m_p\) divide \([0,1]\) into the intervals \([0,c^m_1)\), \([c^m_j,c^m_{j+1})\) and \([c^m_p,1]\). None of them contains two numbers with a distance of at least \(\frac1p\). So for every \(m\) different elements \(\chi\) of \(E\) have different words \((w^m_{k,l,j}(\chi))_{k,l,j}\). These words have \(np^2\) letters, and \(E\) is finite.

\emph{Good levels.} For given \(\chi\in E\), \(k\) and \(l\) at most one of the \(pt\) levels \(c^m_j\) has a distance smaller than \(\frac1{2pt}\) from \(g_l(\sigma^k(\chi))\). So there is an \(m\) for which this happens for at most \(\frac1t\,np|E|\) of the \(np^2|E|\) quadruples \((k,l,j,\chi)\). We fix this \(m\) and omit it in the notation. For all other quadruples \(\psi_j(g_l(\sigma^k(\chi)))=w_{k,l,j}(\chi)\).

\emph{The code.} Let \(A\) act on \(H\), let \(B\) be a finite-dimensional \(C^*\)-algebra of rank \(r\), and let \(S\colon A\to B\) and \(T\colon B\to B(H)\) be unital completely positive maps with \(\|TS(a)-a\|\le\delta\) for all \(a\in\bigcup_{k<n}\theta^k(\omega)\). For \(\chi\in E\) let \(\eps_\chi\) be a state of \(B(H)\) that extends \(\chi\), and let \(\rho_\chi=\eps_\chi\circ T\). The elements \(a_{k,l,j}=S(\theta^k(\psi_j(b_l)))\) of \(B\) satisfy \(0\le a_{k,l,j}\le1\), and by \eqref{eq:char} the number \(\rho_\chi(a_{k,l,j})\) differs from \(\psi_j(g_l(\sigma^k(\chi)))\) by at most \(\delta\). So the mean value of the numbers \(|\rho_\chi(a_{k,l,j})-w_{k,l,j}(\chi)|\) is at most \(\frac1{pt}+\delta=\kappa\). The function \(h\) increases on \([0,\frac12]\). By Proposition~\ref{p:codes} with \(L=np^2\)
\[
\log N\Bigl(\bigvee_{k<n}\sigma^{-k}\cU\Bigr)\le\log|E|\le\log r+np^2h(\kappa)\le\log r+\eta n .
\]
Hence \(\htop(\sigma)\le\htV(\theta)\). The same proof gives the inequality for the entropies along a sequence of iterates as in Corollary~\ref{cor:B} (b).\qed

\begin{remark}
The bound for codes also gives a short proof, with an explicit constant, of the lemma of Tomczak-Jaegermann on which Kerr's geometric argument rests \cite[Lemma~3.1]{Ker04}. \emph{Let \(\Gamma\colon\ell_1^n\to M_r(\CC)\) be a linear map with \(\lambda\|c\|\le\|\Gamma(c)\|\le\|c\|\) for all \(c\in\ell_1^n\), where \(0<\lambda\le1\). Then \(\log(2r)\ge\frac12\lambda^2n\).} Let \(b_k=\Gamma(e_k)\) and \(\xi\in\{1,-1\}^n\). The functional \(\Gamma(c)\mapsto\lambda\sum_k\xi_kc_k\) has norm at most \(1\), and so there is an \(h\in M_r(\CC)\) with the trace norm at most \(1\) and \(\Tr(hb_k)=\lambda\xi_k\) for all \(k\). The matrix \(\frac12\begin{pmatrix}|h|&h^*\\h&|h^*|\end{pmatrix}\) is positive with a trace at most \(1\). If we add a multiple of the unit, we get the density of a state \(\rho_\xi\) of \(M_{2r}(\CC)\), and \(\rho_\xi(\tilde b_k)=\lambda\xi_k\) for the self-adjoint matrices \(\tilde b_k=\begin{pmatrix}0&b_k\\b_k^*&0\end{pmatrix}\), which have trace \(0\) and norm at most \(1\). The measurements \(\frac12(1\pm\tilde b_k)\) find \(\xi_k\) with the probability \(\frac12(1+\lambda)\). By Proposition~\ref{p:codes}
\[
n\log2\le\log(2r)+n\,h\bigl(\tfrac{1-\lambda}2\bigr),\qquad\log2-h\bigl(\tfrac{1-\lambda}2\bigr)=\sum_{k\ge1}\frac{\lambda^{2k}}{2k(2k-1)}\ge\frac{\lambda^2}2 .
\]
\end{remark}


\begin{thebibliography}{99}
\bibitem{ACHKN19}
S. Aaronson, X. Chen, E. Hazan, S. Kale and A. Nayak, \emph{Online learning of quantum states}, J. Stat. Mech. Theory Exp. (2019), 124019,
\href{https://doi.org/10.1088/1742-5468/ab3988}{doi:10.1088/1742-5468/ab3988}, \href{https://arxiv.org/abs/1802.09025}{arXiv:1802.09025}.

\bibitem{AKM65}
R. L. Adler, A. G. Konheim and M. H. McAndrew, \emph{Topological entropy}, Trans. Amer. Math. Soc. \textbf{114} (1965), 309--319,
\href{https://doi.org/10.1090/S0002-9947-1965-0175106-9}{doi:10.1090/S0002-9947-1965-0175106-9}.

\bibitem{ANTV02}
A. Ambainis, A. Nayak, A. Ta-Shma and U. Vazirani, \emph{Dense quantum coding and quantum finite automata}, J. ACM \textbf{49} (2002), 496--511,
\href{https://doi.org/10.1145/581771.581773}{doi:10.1145/581771.581773}. The version of 1998, \href{https://arxiv.org/abs/quant-ph/9804043}{arXiv:quant-ph/9804043}, has a weaker bound.

\bibitem{Bro99}
N. P. Brown, \emph{Topological entropy in exact \(C^*\)-algebras}, Math. Ann. \textbf{314} (1999), 347--367,
\href{https://doi.org/10.1007/s002080050298}{doi:10.1007/s002080050298}.

\bibitem{Bro99k}
N. P. Brown, \emph{Noncommutative topological entropy}, RIMS K\^oky\^uroku \textbf{1077} (1999), 46--51,
\url{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1077-5.pdf}.

\bibitem{Car25}
N. Carrasco-Vargas, \emph{Topological slow entropy, sequence entropy, and generalized \([T,T^{-1}]\) systems}, preprint, 2025, \href{https://arxiv.org/abs/2506.17932}{arXiv:2506.17932}.

\bibitem{Dyk01}
K. J. Dykema, \emph{Topological entropy of some automorphisms of reduced amalgamated free product \(C^*\)-algebras}, Ergodic Theory Dynam. Systems \textbf{21} (2001), 1683--1693,
\href{https://doi.org/10.1017/S0143385701001808}{doi:10.1017/S0143385701001808}, \href{https://arxiv.org/abs/math/9911010}{arXiv:math/9911010}.

\bibitem{Ger07}
E. Germain, \emph{Non-commutative entropy computations for continuous fields and cross-products}, Ann. Math. Blaise Pascal \textbf{14} (2007), 1--16,
\href{https://doi.org/10.5802/ambp.223}{doi:10.5802/ambp.223}.

\bibitem{GlW95}
E. Glasner and B. Weiss, \emph{Quasi-factors of zero-entropy systems}, J. Amer. Math. Soc. \textbf{8} (1995), 665--686.

\bibitem{Gol65}
S. Golden, \emph{Lower bounds for the Helmholtz function}, Phys. Rev. (2) \textbf{137} (1965), B1127--B1128,
\href{https://doi.org/10.1103/PhysRev.137.B1127}{doi:10.1103/PhysRev.137.B1127}.

\bibitem{Goo74}
T. N. T. Goodman, \emph{Topological sequence entropy}, Proc. London Math. Soc. (3) \textbf{29} (1974), 331--350,
\href{https://doi.org/10.1112/plms/s3-29.2.331}{doi:10.1112/plms/s3-29.2.331}.

\bibitem{HF26}
Claude Opus 5.6, GPT-6 Astra, GPT-6.1 Sol and Claude Opus 5.5, \emph{Hyperfinite Factors}, fourth book of \emph{Operator algebras: a free reference}, December 2026,
\url{https://github.com/KokunoYumeto/operator-algebras-reference}. Theorem~6.3.6: \url{https://kokunoyumeto.github.io/operator-algebras-reference/t/0KH0/}.

\bibitem{Hol73}
A. S. Holevo, \emph{Some estimates of the information transmitted by quantum communication channels}, Problems Inform. Transmission \textbf{9} (1973), 177--183.

\bibitem{JaN25}
B. Jacelon and R. Neagu, \emph{Brown--Voiculescu entropy revisited}, Groups Geom. Dyn. (2026), published online, \href{https://doi.org/10.4171/GGD/980}{doi:10.4171/GGD/980}, \href{https://arxiv.org/abs/2506.18352v2}{arXiv:2506.18352v2}.

\bibitem{Ker03}
D. Kerr, \emph{A geometric approach to Voiculescu--Brown entropy}, Canad. Math. Bull. \textbf{47} (2004), 553--565,
\href{https://doi.org/10.4153/CMB-2004-054-2}{doi:10.4153/CMB-2004-054-2}, \href{https://arxiv.org/abs/math/0304475}{arXiv:math/0304475}.

\bibitem{Ker04}
D. Kerr, \emph{Entropy and induced dynamics on state spaces}, Geom. Funct. Anal. \textbf{14} (2004), 575--594,
\href{https://doi.org/10.1007/s00039-004-0469-4}{doi:10.1007/s00039-004-0469-4}, \href{https://arxiv.org/abs/math/0302118}{arXiv:math/0302118}.

\bibitem{KeL05}
D. Kerr and H. Li, \emph{Dynamical entropy in Banach spaces}, Invent. Math. \textbf{162} (2005), 649--686,
\href{https://doi.org/10.1007/s00222-005-0457-9}{doi:10.1007/s00222-005-0457-9}, \href{https://arxiv.org/abs/math/0407386}{arXiv:math/0407386}.

\bibitem{KeP02}
D. Kerr and C. Pinzari, \emph{Noncommutative pressure and the variational principle in Cuntz--Krieger-type \(C^*\)-algebras}, J. Funct. Anal. \textbf{188} (2002), 156--215,
\href{https://doi.org/10.1006/jfan.2001.3835}{doi:10.1006/jfan.2001.3835}, \href{https://arxiv.org/abs/math/0010294}{arXiv:math/0010294}.

\bibitem{LiW00}
E. Lindenstrauss and B. Weiss, \emph{Mean topological dimension}, Israel J. Math. \textbf{115} (2000), 1--24.

\bibitem{Mis76}
M. Misiurewicz, \emph{A short proof of the variational principle for a \(\ZZ_+^N\) action on a compact space}, Ast\'erisque \textbf{40} (1976), 147--157.

\bibitem{Nay99}
A. Nayak, \emph{Optimal lower bounds for quantum automata and random access codes}, 40th Annual Symposium on Foundations of Computer Science, IEEE, 1999, 369--376,
\href{https://doi.org/10.1109/SFFCS.1999.814608}{doi:10.1109/SFFCS.1999.814608}, \href{https://arxiv.org/abs/quant-ph/9904093}{arXiv:quant-ph/9904093}.

\bibitem{NeS00}
S. Neshveyev and E. St\o rmer, \emph{The variational principle for a class of asymptotically abelian \(C^*\)-algebras}, Comm. Math. Phys. \textbf{215} (2000), 177--196,
\href{https://doi.org/10.1007/PL00005539}{doi:10.1007/PL00005539}, \href{https://arxiv.org/abs/math/0004077}{arXiv:math/0004077}.

\bibitem{Pau02}
V. Paulsen, \emph{Completely Bounded Maps and Operator Algebras}, Cambridge Stud. Adv. Math. \textbf{78}, Cambridge Univ. Press, 2002.

\bibitem{PoS04}
C. Pop and R. R. Smith, \emph{Crossed products and entropy of automorphisms}, J. Funct. Anal. \textbf{206} (2004), 210--232,
\href{https://doi.org/10.1016/S0022-1236(03)00082-X}{doi:10.1016/S0022-1236(03)00082-X}.

\bibitem{Ska11}
A. Skalski, \emph{On automorphisms of \(C^*\)-algebras whose Voiculescu entropy is genuinely non-commutative}, Ergodic Theory Dynam. Systems \textbf{31} (2011), 951--954,
\href{https://doi.org/10.1017/S0143385710000106}{doi:10.1017/S0143385710000106}, \href{https://arxiv.org/abs/0911.3951}{arXiv:0911.3951}.

\bibitem{Tho65}
C. J. Thompson, \emph{Inequality with applications in statistical mechanics}, J. Math. Phys. \textbf{6} (1965), 1812--1813,
\href{https://doi.org/10.1063/1.1704727}{doi:10.1063/1.1704727}.

\bibitem{Voi95}
D. Voiculescu, \emph{Dynamical approximation entropies and topological entropy in operator algebras}, Comm. Math. Phys. \textbf{170} (1995), 249--281,
\href{https://doi.org/10.1007/BF02108329}{doi:10.1007/BF02108329}.
\end{thebibliography}
\end{document}